\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hmargin=1.00in,vmargin=0.97in,headheight=16pt,headsep=17pt,footskip=31pt]{geometry}
\usepackage{xcolor,fancyhdr,enumitem}
\usepackage[bookmarksnumbered,unicode,pdfencoding=auto]{hyperref}
\definecolor{ink}{HTML}{172D40}
\definecolor{teal}{HTML}{005C59}
\definecolor{slate}{HTML}{45596B}
\hypersetup{colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal,
 pdftitle={Relative Schanuel for several elliptic curves},
 pdfauthor={Christopher D. Long; Antoine-Auguste Le Blanc},
 pdfkeywords={elliptic periods, modular Schanuel, Kummer paths}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\setlist{leftmargin=1.6em,topsep=.35em,itemsep=.3em,parsep=0pt}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\kbar}{\overline{\mathbb Q}}
\newcommand{\Fa}{F_{\rm ab}}\newcommand{\Fo}{F_{\rm one}}
\newcommand{\calL}{\mathcal L}
\newcommand{\om}{\omega}\newcommand{\Tr}{\mathrm{tr}}

\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\GL}{GL}

\newcommand{\oai}{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1}
\newcommand{\lean}{\oai/lean/OAI/NumberTheory/Transcendence}
\newcommand{\HH}{\mathfrak H}
\newcommand{\sll}{\mathfrak{sl}_2}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Ga}{\mathbb G_a}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\disc}{\mathcal D}
\newcommand{\ZP}{\oai/preprints/Effective-Zilber-Pink-for-mixed-Shimura-varieties-December-11-2026}
\title{\vspace{-1.65em}\bfseries\color{ink}Relative Schanuel for several elliptic curves}
\author{Christopher D. Long \and Antoine-Auguste Le Blanc\thanks{Le Blanc cryptographic author identifier\newline
\texttt{b604812530b3535b23d6dbb0f5abe32d1ed1a9de35fb4f7d04d62cff08ea19c8}}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We deduce both bounds in Goel's multi-orbit conjecture from
Theorem 7.6(ii) of OpenAI's preprint on effective Zilber--Pink for
mixed Shimura varieties. For non-CM points $t_1,\ldots,t_n$ in
distinct Hecke orbits, the $4n$ numbers $t_i,j(t_i),j'(t_i),j''(t_i)$
have transcendence degree at least $3n$. Adjoining $\pi$ and the
nomes gives at least $3n+1+r$, where $r$ is the dimension of the
rational span of $1,t_1,\ldots,t_n$ minus one. The proof allows transcendental
$j$-invariants. We pass from finite precision to a pointwise
inclusion by lifting rational directions to vector fields and
placing the nearby Mumford--Tate groups in a single algebraic
group. We also obtain relative bounds over two fields of periods
and joint algebraic independence results at zeros of $E_2$.
\end{abstract}

\section{Statements and dependencies}
For a single elliptic curve the non-CM condition determines the
dimension of its Mumford--Tate group. With several curves there is
a further difficulty. Even when the given curves are pairwise
nonisogenous, curves at nearby points can become isogenous. We
will impose the independence conditions only at the given point.
The relative theorem extends the exponential rank formula of
\cite{LLB}. The absolute theorem answers \cite[Conjecture~6.1]{Goel}
under the comparison input specified below.

Write $k=\kbar$, $T=2\pi i$, $q(t)=\exp(Tt)$ and
$\calL=\{z\in\C:\exp z\in k^\times\}$. As in \cite[Theorem~1.1]{LLB},
take the following pairs $(F,D)$, with algebraic closure inside $\C$.
Both fields include $T$ and all convergent multiple zeta values.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Field & Further generators over $k$, before algebraic closure & $D$\\
\midrule
$\Fa$ & periods of $H^1$ of all abelian varieties over $k$ & $\Q T$\\
$\Fo$ & periods of all Deligne $1$-motives over $k$ & $\calL$\\
\bottomrule
\end{tabular}
\end{center}
Here $\calL$ is a rational vector space contained in $\Fo$, by the
Kummer periods of algebraic endpoints. For a finite tuple $z$ let $r_D(z)$ be its rational rank modulo $D$.
For $t$ in the complex upper half-plane $\HH$ write $J(t)=(t,j(t),j'(t),j''(t))$ with ordinary derivatives, and
$J(\boldsymbol\tau)$ for the concatenation. Use $d$ for the field
differential over the indicated ground field. Put
$\om_F(z)=dz-d(e^z)/e^z$ in $\Omega^1_{\C/F}$.

\begin{thm}[Relative bound under the stated inputs]\label{th:rel}
Let $\tau_1,\ldots,\tau_m\in\HH$ lie in distinct
$\GL_2^+(\Q)$-orbits and have transcendental $j$-invariants.
For either pair and every finite tuple $z$ in $\C$,
\[
 \trdeg_F F(J(\boldsymbol\tau),z,\exp z)\ \ge\ 3m+r_D(z).
\]
More precisely the three traceless discrepancy entries per curve
defined in \S\ref{sec:frames}, together with the $\om_F(z_a)$,
have joint rank exactly $3m+r_D(z)$.
\end{thm}

The restriction on $j$ matters over these fields. If $j(t)$ is algebraic then $J(t)\in\Fa^4$ by the forward
period formulas in \S\ref{sec:frames}. Thus for a tuple with both
kinds of invariants the relative lower bound counts the classes
with transcendental $j$. Over $k$ all non-CM classes contribute.

\begin{thm}[Absolute bounds under comparison, cf.\ {\cite[Conjecture~6.1]{Goel}}]\label{th:abs}
Let $\tau_1,\ldots,\tau_n\in\HH$ be non-CM in distinct
$\GL_2^+(\Q)$-orbits. Write $r=\dim_\Q\langle 1,\tau_1,\ldots,\tau_n\rangle-1$.
Then
\begin{align}
 \trdeg_k k(J(\boldsymbol\tau)) &\ge 3n,\label{eq:b1}\\
 \trdeg_k k(\pi,J(\boldsymbol\tau),q(\boldsymbol\tau)) &\ge 3n+1+r.\label{eq:b2}
\end{align}
\end{thm}

\paragraph{Status of the inputs.}
All new conclusions use the written Theorem~7.6(ii) of \cite{ZP}
in its ordinary enlargement regime, unless a separate route is specified. We also use the Hodge and
regular singular facts recalled in that paper. The relative version
uses the finite mixed Tate presentations and weight information of
\cite{Zeta} and the $1$-motive comparison in \cite{Jossen}.
The larger field also uses \cite{AB}. The absolute bounds require
none of those three inputs. For them it suffices to assume
Theorem~7.6(ii) for sums of Legendre homology, Tate and Kummer
blocks on their product base. No nonisogeny assumption at an
approximating point is made.

\paragraph{Relation to previous work.}
The bound \eqref{eq:b1} is modular Schanuel with derivatives
\cite[Conjecture~3.2]{BE}, \cite[Conjecture~2.3]{Ete}, on choosing
one representative per non-CM orbit. For a general tuple the
corresponding bound follows by taking this subtuple.
Goel proves the single-orbit case and discusses its relation to
the fixed-curve results of \cite{LLB} in \cite[\S5]{Goel}.
A stronger equality for joint differentials is formulated in
\cite{JD}. Its generic-point implication there assumes the
comparison property. See also \cite[Proposition~10.1]{LLB}.
Here we prove only the inclusion we need, starting directly from
the finite-precision theorem.

\section{From finite precision to a pointwise inclusion}\label{sec:point}
We specify the input from \cite[\S7.6]{ZP}. Let $S$ be smooth,
connected and quasi-projective over $k$, with a fixed path-geometric
(PG) system as in Definitions~6.4 and 6.7 there. Pass to a connected
finite \'etale level cover trivializing the integral lattice modulo
$4$ and include a separate Tate summand. Choose an interior sector
with a flat lattice marking and a de Rham frame algebraic over $k$.
Use the closed affine chart embedding of that theorem, including
inverse matrices. Take no extra coordinates. Write $V$ for the
marked rational Betti space and view block matrices in $\GL(V)$.

In the frame space let $p=(x,c(x))$, where $c$ is the actual
horizontal comparison in the chosen branch. Define
\[
 \Phi(y,\sigma)=c(y)^{-1}\sigma,\qquad
 \Omega=\Phi^{-1}d\Phi=\sigma^{-1}\nabla\sigma .
\]
Thus $\Phi$ is holomorphic locally, and $\Omega$ is algebraic over
$k$ in the frame variables. Take a smooth $k$-open $W$ of the
$k$-Zariski locus of $p$ containing $p$. Set
\[
 E=\Omega_p(T_pW_\C)\subseteq \operatorname{End}(V_\C).
\]
Write $M_a$ for the rational Mumford--Tate group at the base of
a marked frame point $a$, and $\mathfrak m_a=\Lie(M_a)_\C$.

\begin{prop}[Exact lower inclusion]\label{prop:point}
Assume \cite[Theorem~7.6(ii)]{ZP} in the ordinary ultrapower
setting for this system. Then $\mathfrak m_p\subseteq E$.
\end{prop}

Two features of the comparison input will be essential. The
submersion is on the algebraic residue locus, and a representative
where it holds can be chosen on the comparison graph. We first
explain why the latter requirement lets us use one fixed space $E$.

\paragraph{The local fiber.}
Since $p$ is $k$-generic on $W$, the algebraic matrix of
$\Omega|_{TW}$ in local $k$-bases has its maximum rank there.
That rank is constant on a neighborhood. Left translation by
$\Phi^{-1}$ is invertible, so $\Phi|_W$ has the same constant rank.
Take one holomorphic constant rank chart around $p$ and write
$L$ for its local fiber over $1$. In this chart the image is a
single smooth germ at $1$, whence
\begin{equation}\label{eq:fiber}
              \Omega_a(T_aW_\C)=E\qquad (a\in L).
\end{equation}
Shrinking this chart is harmless. All statements below about closure
on $L$ refer to ordinary complex topology.

\begin{lem}[Approximation on the actual graph]\label{lem:gap}
One has $p\in\overline{\{a\in L:\mathfrak m_a\subseteq E\}}$.
\end{lem}
\begin{proof}
Use the countably saturated ultrapower of \cite[\S7.1]{ZP} with
infinite scale $u$, $g=0$ and $p$ fixed. Recall the conventions of
\cite[\S\S7.4--7.5]{ZP}. Low lists of polynomials have length,
degrees, common number field degree and logarithmic heights at most
$u^{o(1)}$, meaning bounded by $u^\epsilon$ for every positive
standard rational $\epsilon$. In particular each fixed finite list
over $k$ is low. A number $b$ is moderate if
$\log^+|b|\le u^{o(1)}$ and negligible if zero or its inverse is
not moderate. All coordinates of $p$ are moderate and negligible
displacements are infinitesimal. Residues are taken modulo the
negligible ideal. Gap means that every low polynomial with
negligible value vanishes. Write $Y$ for the residue low locus of
$p$ and $X$ for that of $x$, as in \cite[Lemma~7.5]{ZP}.

By the last clause of \cite[Theorem~7.6(ii)]{ZP} take a representative
$a$ with gap of the same residue \emph{on the graph itself}, with
the continued marking. Each defining equation over $k$ of the closed
locus of $p$ takes negligible value at $a$ and so vanishes by gap.
These equations hold on $Y$ since it is the exact low locus of $a$
\cite[Lemmas~7.3 and 7.5]{ZP}. The fixed open conditions at $p$
persist at $a$. Thus $Y\subseteq{}^*W$ locally at $a$, and $a$
lies in $ {}^*L$, infinitely close to $p$. Its base is smooth on $X$
by the same lemmas. Indeed the base subtuple inherits gap, and
the smooth open of each irreducible low locus is low by the
Jacobian criterion and \cite[Lemma~7.2]{ZP}.

For clarity write $a=[a_\nu]$, $X=[X_\nu]$ and $Y=[Y_\nu]$. The
generic group $M_X$ in this regime is internal, with the marking at
the base of $a$. The usual inclusion of a fiber group in the generic
group on a marked smooth locus \cite[\S6.1]{ZP} applies componentwise
to $X_\nu$. With $ {}^*\mathfrak m(a)=[\mathfrak m_{a_\nu}]$,
\[
 {}^*\mathfrak m(a)\subseteq\Lie(M_X)_{{}^*\C}
  ={}^*\Omega_a(T_aY)\subseteq{}^*\Omega_a(T_a{}^*W)
  ={}^*E .
\]
The first equality is the submersion assertion. The last equality
is the transfer of \eqref{eq:fiber}. For any fixed neighborhood of
$p$ the indices with $a_\nu$ in that neighborhood, on $L$ and
satisfying $\mathfrak m_{a_\nu}\subseteq E$ belong to the ultrafilter.
This proves the claim. Only these internal conditions are read componentwise.
No transfer of the external gap predicate is required.
\end{proof}

\begin{lem}[Constant rational directions]\label{lem:bracket}
$R=E\cap\operatorname{End}(V)$ is a Lie algebra over $\Q$.
Here $\operatorname{End}(V)$ means rational endomorphisms.
\end{lem}
\begin{proof}
Put $K=k(W)$, evaluated in $\C$ at $p$. For $u\in R$ the system
$\Omega(X)=u$ at the generic point is a linear system over $K$
which has a solution after extension to $\C$. The two ranks, with
and without the augmented column, are unchanged by scalar extension.
Thus there is a rational vector field $X$ on $W$ with
$\Omega(X)=u$ identically. Take $Y'$ similarly for $v\in R$.
These fields are regular at $p$ because their domains include
nonempty $k$-opens. On a common neighborhood the Maurer--Cartan
identity gives
\[
 -\Omega([X,Y'])=d\Omega(X,Y')=-[u,v],
\]
since both evaluations are constant. Evaluation at $p$ proves
$[u,v]\in R$. We need no Lie algebra assertion for the entire
complex subspace $E$.
\end{proof}

Genericity here concerns the ordinary $k$-locus. To see why the
choice of locus matters, consider the surface of matrices
$\left(\begin{smallmatrix}1&x\\y&1\end{smallmatrix}\right)$ with
$xy\ne1$. The Maurer--Cartan image at the identity is spanned
by the two off-diagonal matrix units and misses their bracket.

\begin{lem}[A single rational group]\label{lem:group}
There is a connected algebraic subgroup $H\subseteq\GL(V)$ over
$\Q$ with $\Lie(H)_\C\subseteq E$ containing every connected
rational algebraic subgroup with that property.
\end{lem}
\begin{proof}
The condition is equivalent to $\Lie(H)\subseteq R$. Choose a
group $H$ satisfying it of largest dimension, starting with the
trivial group. If $J$ is another candidate, both $H$ and $J$
normalize $R$. Indeed the Lie algebra of its stabilizer under
conjugation contains $R$ by Lemma~\ref{lem:bracket}. Apply
connectedness and smoothness in characteristic zero to each
intersection with this stabilizer. Indeed, the Lie algebra of the
intersection is the intersection of the two Lie algebras, so the
intersection has full dimension in the connected candidate.

The closures of the products $(HJ)^d$ are nested irreducible
varieties defined over $\Q$. Their dimensions stabilize, so they
eventually agree. The common closure $P$ is a connected subgroup,
as it is the closure of the union of these products, the group
generated by $H$ and $J$. Choose $d$ with dominant product map
$(H\times J)^d\to P$. In characteristic zero its differential is
surjective at a general point. For $b=b_1\cdots b_{2d}$ the
right-translated differential is
\[
 (\delta b)b^{-1}=\sum_i\operatorname{Ad}(b_1\cdots b_{i-1})
                  \big((\delta b_i)b_i^{-1}\big).
\]
Every term lies in $R_\C$ by normalization. Thus $\Lie(P)_\C$
lies in $R_\C$, giving $\Lie(P)\subseteq R$ by descent.
Maximal dimension forces $P=H$. In particular $J\subseteq H$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:point}]
Take $H$ from Lemma~\ref{lem:group}. Since each $M_a$ is connected
and rational \cite[Lemma~6.1]{ZP}, all $a\in L$ with
$\mathfrak m_a\subseteq E$ satisfy $M_a\subseteq H$.
By Chevalley's theorem \cite[Theorem~4.27]{Milne}, $H$ is the
setwise stabilizer of a rational line $\ell$ in a finite direct
sum of mixed tensor powers of $V$. Indeed a rational representation
of $\GL(V)$ embeds in such a sum by tensor generation
\cite[proof of Proposition~2.20]{DM} and complete reducibility.

By Tannakian duality \cite[Theorem~2.11]{DM} applied to the category generated by the marked fiber, stability of $\ell$
is equivalent to its being a sub-mixed Hodge structure. Along our
chart the weight filtration is flat. The least $w$ with
$\ell\subseteq W_w$ is therefore fixed. At a point where $\ell$
is a substructure it must have type $(r,r)$ with $w=2r$, since it
is a rational line. Thus $\ell_\C\subseteq F^r$ at points approaching
$p$. This closed condition holds at $p$ by continuity of the tensor
Hodge filtration. A nonzero rational generator in $W_{2r}\cap F^r$
defines a Hodge map $\Q(-r)\to\text{tensor space}$ at $p$.
Its image is a substructure by strictness
\cite[Th\'eor\`eme~2.3.5]{Del}. Consequently $M_p\subseteq H$, giving
$\mathfrak m_p\subseteq\Lie(H)_\C\subseteq E$.
\end{proof}

\begin{rem}
The argument uses a fixed rational line only after constructing $H$.
The approximating groups themselves can vary without bound.
Taking a limit of their dimensions or postulating continuity of
Mumford--Tate groups would not give the inclusion. No arithmetic
genericity of the original point on the residue low locus is needed.
\end{rem}

\section{The elliptic and path frames}\label{sec:frames}
Following \cite[\S3]{Goel}, for each $t$ choose a Legendre parameter $\lambda$ with
$j(t)=256(1-\lambda+\lambda^2)^3/(\lambda^2(1-\lambda)^2)$.
Use the short Weierstrass model $y^2=4x^3-g_2x-g_3$ obtained by
translation and scaling from the Legendre equation. Its coefficients
belong to $k(\lambda)$. In the basis dual to $dx/y,x\,dx/y$ and
an oriented cycle basis of ratio $t$ the comparison on homology is
\[
 C=\begin{pmatrix}\omega_1&\omega_2\\-\eta_1&-\eta_2\end{pmatrix},
 \qquad t=\omega_2/\omega_1,\qquad\det C=T .
\]
The second row follows from $\zeta'=-\wp$. The determinant is
Legendre's relation. Let $A$ be the algebraic connection matrix in
this de Rham frame, so $dC+AC=0$ for analytic horizontal transport.
For \emph{field} differentials, define
\[
     \disc=C^{-1}(dC+A C),\qquad
     \disc^0=\disc-\tfrac12\Tr(\disc)I_2 .
\]
Here the one-form $A$ is evaluated via field differentials of the
base coordinates. The trace of $A$ is zero by the constant analytic
determinant. Thus $\Tr(\disc)=dT/T$. Use entries $11,12,21$ of
$\disc^0$. Relative to either field of Theorem~\ref{th:rel}, $dT=0$.

For an explicit formula put $a=g_2$, $b=g_3$, $\Delta=a^3-27b^2$,
$h=a^2 da-18b\,db$, $v=3b\,da-2a\,db$. Then
\[
        A=\frac1{\Delta}\begin{pmatrix}
             h/4 & 3v/2\\ -av/8 & -h/4
        \end{pmatrix}.
\]
To check the sign, let $f=(1,x)^{\mathsf t}dx/y$.
Differentiate at fixed $x$ away from $y=0$. There
$d_{\rm base}f+Af=d_x(R/y)$, where $d_x$ acts along the curve
on each coefficient and
\[
 R=\frac1{\Delta}
 \begin{pmatrix}
 -av/2-hx/2+3vx^2\\
 3bv/4+avx/4-hx^2/2
 \end{pmatrix}.
\]
Multiply by $y^3/dx$ to check the polynomial identities.
Restriction on $H^1$ to this further open is injective by
localization, so this computes the connection on the original
blocks.

For $y=e^z\ne1$ choose a path from $1$ to $y$ with logarithm $z$
as in \cite[\S10.1]{ZP}. In loop and path
order the Kummer matrices are
\[
 C_y=\begin{pmatrix}T&z\\0&1\end{pmatrix},\qquad
 A_y=\begin{pmatrix}0&-dy/y\\0&0\end{pmatrix},\qquad
 C_y^{-1}(dC_y+A_y C_y)=
   T^{-1}\begin{pmatrix}dT&dz-dy/y\\0&0\end{pmatrix}.
\]
In rank arguments we choose a basis subtuple modulo $D$, so the
retained endpoints avoid $1$. The Tate block has discrepancy $dT/T$.

\paragraph{Checking the presentation.}
Work on the product of the Legendre and punctured unit parameter
spaces over $k$. Deleting the origin of the elliptic curve leaves
$H^1$ unchanged by the localization sequence. This gives smooth
affine cohomology in top degree and $H_1\simeq H^1(1)$ by
polarization. For the Kummer path use
$H^1(\Gm,\{1,y\})(1)$ by the determinant pairing. The relative
cohomology before twisting is $H^2(X_y)(1)$ for the smooth affine
surface $X_y=\{uv=(w-1)(w-y),\,w\ne0\}$ by \cite[\S10.1]{ZP}.
The Tate line comes from a twisted point. All are PG with unit
anchor. Products and sums preserve the presentation. The level
cover adds only coordinates algebraic over the base tuple. A change of de Rham frame
over $k$ leaves the discrepancy unchanged by the connection
transformation rule. A constant rational Betti change conjugates it.

\paragraph{Field interpretation.}
The tangent space of the $k$-locus at $p$ consists of assignments
of values to the coordinate differentials respecting all algebraic
relations. Equivalently these are the restrictions of
$k$-derivations $\C\to\C$. Indeed derivations on $k(p)$ extend by a
transcendence basis and separability. Thus $E$ of
Proposition~\ref{prop:point} is the simultaneous range of all
the displayed discrepancies. On a constant block $P$ the value is
$P^{-1}dP$. Prescribing zero there forces the derivation to kill
every entry of $P$.

\begin{lem}[Fields, after {\cite[Lemma~3.1]{Goel}}]\label{lem:field}
At a non-CM point the following fields have the same algebraic closure,
without adjoining the nome,
\[
 k(\lambda,C),\qquad k(T,J(t)),\qquad k(T,t,E_2(t),E_4(t),E_6(t)).
\]
\end{lem}
\begin{proof}
Write $\partial=T^{-1}d/dt$ for the analytic modular derivative.
For the Eisenstein series normalized to have constant term one,
the lattice identities of \cite[Lemma~3.1]{Goel} and Ramanujan's
differential equations \cite{Ram} give
\begin{align*}
 E_2&=-12\omega_1\eta_1/T^2,&
 E_4&=12g_2(\omega_1/T)^4,&
 E_6&=-216g_3(\omega_1/T)^6,\\
 j&=1728 E_4^3/(E_4^3-E_6^2),&
 \partial j&=-jE_6/E_4,&
 E_4&=(\partial j)^2/(j(j-1728)),
\end{align*}
\[
 E_2=\frac{6\partial^2j}{\partial j}
       -\frac{(7j-6912)\partial j}{j(j-1728)} .
\]
Non-CM excludes $j=0,1728$, so all divisions are valid. Recover
$\lambda$ algebraically from $j$, then $\omega_1$ from its fourth
power, $\omega_2=t\omega_1$, $\eta_1$ from $E_2$, and $\eta_2$
from the determinant. The same formulas give the converse.
At $j=0,1728$ the forward inclusion still holds by differentiating
the quotient for $j$ directly with Ramanujan's equations. Its
denominator is nonzero on $\HH$.
\end{proof}

\section{Counting the absolute directions}
\begin{lem}\label{lem:pure}
For pairwise nonisogenous non-CM complex elliptic curves the joint
Mumford--Tate group on homology with the Tate line is
\[
  \{(g_1,\ldots,g_n,a)\in\GL_2^n\times\Gm:\det g_i=a\ \text{for all }i\}.
\]
\end{lem}
\begin{proof}
The determinants are Tate by polarization. The group on one curve
is reductive by polarizability. A rational Hodge map on homology
is complex linear on the universal covers and carries the source
lattice into the target lattice after clearing denominators. Thus a
nonzero map between these homologies yields an isogeny. In particular
the commutant is $\Q$ by non-CM, so the representation is absolutely
irreducible.
Its derived algebra is a nonzero semisimple subalgebra of
$\sll$, hence all of $\sll$. Projection to each summand group is onto by
\cite[Proposition~2.21]{DM}. The joint derived algebra is subdirect
in the sum of these simple algebras. A proper such subalgebra would
identify a pair by a graph isomorphism, by decomposing it into
simple ideals and examining their projections. The standard modules
of the identified pair are isomorphic over $\Q$ (all automorphisms
of split $\sll$ are inner over $\Q$ in $\mathrm{PGL}_2$).
The connected center acts by scalars identical on the pair, since
their squares agree. Connectedness gives a nonzero rational Hodge
map, hence an isogeny, a contradiction. The Tate projection is onto.
This proves the assertion by dimension and connectedness.
\end{proof}

\begin{lem}\label{lem:path}
Let the pure system consist of any polarizable pure blocks together
with the Tate line, with reductive joint group $R$. For $z_1,\ldots,z_s$
independent modulo $\Q T$, adjoining their Kummer paths to this
system adds the full kernel $\Ga^s$ over $R$.
\end{lem}
\begin{proof}
The kernel lies in the translations of the path lifts by the loop.
A proper subgroup would be killed by some nonzero rational linear
form $(a_j)$, since algebraic subgroups of vector groups in
characteristic zero are linear. Pull the extensions back along the
diagonal unit and push out the loop lines by this form. The resulting
extension factors through $R$, so splits by reductivity. In the
marked basis its $F^0$ is spanned by the path lift minus
$(\sum a_jz_j/T)$ times the loop. A rational splitting thus forces
$\sum a_jz_j\in\Q T$, which is excluded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:abs}]
The orbit condition is precisely nonisogeny, by commensurability of
lattices up to homothety. This holds for all complex elliptic curves,
regardless of the fields of definition. For an arbitrary tuple $z$ choose a basis
subtuple modulo $\Q T$. Applying Proposition~\ref{prop:point} and
the two lemmas, then bounding tangent rank by dimension and using
Lemma~\ref{lem:field}, gives
\begin{equation}\label{eq:general}
 \trdeg_k k(T,J(\boldsymbol\tau),z,\exp z)\ \ge\ 1+3n+r_{\Q T}(z).
\end{equation}
Here the frame tuple on the level cover is algebraic over the
field on the left by the finite cover, the displayed Kummer matrices
and the field lemma. The identity component has dimension
$1+3n+r_{\Q T}(z)$ on the retained blocks. This argument uses only the
point group of the original tuple. Take $z_i=T\tau_i$, already present. A rational relation among the
$\tau_i$ modulo $\Q$ exponentiates after denominators are cleared
to a multiplicative relation up to a root of unity. Thus the omitted
nomes are algebraic over the $r$ chosen ones. This proves
\eqref{eq:b2}. Removing the nomes and $T$ costs at most $r+1$,
which proves \eqref{eq:b1}. This is a lower bound on the total transcendence degree. It need not give an increment of $r+1$ over the modular field.
\end{proof}

\section{Keeping the fixed periods constant}\label{sec:relative}

\paragraph{Finite systems.}
It suffices to work over the entries of a finite collection $P$ of
fixed comparison blocks including $T$. For $\Fa$ take pure abelian
homologies and for $\Fo$ take $1$-motives over $k$. In each case
also include a finite mixed Tate system $V_N$ for the multiple
zeta values. Here are the precise presentation checks.

\begin{enumerate}
\item Each abelian variety over $k$ is a quotient of a Jacobian, by
taking a smooth ample complete intersection curve and using weak
Lefschetz. Thus its homology is a subquotient of the cohomology
of an affine curve with a Tate twist, compatibly in all realizations.
One may use the abelian block itself, retaining purity.

\item For $1$-motives we can enlarge to finite sums of $H_1(C,D')$
for smooth affine curves over $k$ and finite reduced sets $D'$,
by \cite[Theorem~4.5, Lemma~5.7 and Corollary~5.9]{AB} as in
\cite[\S2]{LLB}. Indeed, rationally, every finite diagram comodule
embeds by its coaction into copies of the coefficient coalgebra.
Finitely many coefficient spaces of diagram objects suffice for
its image, and each is a quotient of copies of its diagram object. These pairs give $1$-motives via the generalized
Jacobian of the smooth completion with reduced modulus at the missing
points and the lattice of degree-zero divisors on $D'$ (componentwise).
A subquotient uses rational and algebraic base changes in Betti
and de Rham spaces respectively, so the larger entries suffice.

We spell out the suspension for a possibly nonprincipal divisor,
following \cite[\S8.1]{Mon}, \cite[\S10.1]{ZP} and
\cite[\S8]{LLB}. Put $\mathcal B=\mathcal O_C(D')$ and let $s$
be its section with divisor $D'$. In the total space of
$\mathcal O_C\oplus\mathcal B$ take the surface $uv=s$, where $u$
is scalar and $v$ lies in the line fiber. It is affine and smooth,
using simple zeros of $s$. Passing to the pair relative to $v=0$
preserves $H^2$, since the divisor is a disjoint union of affine
lines. Removing $u=0$ from this pair preserves cohomology by purity,
since the support term uses affine lines relative to their origins
and the divisors meet transversely. What remains is
$\Gm\times(C,D')$, with $H^2=H^1(C,D')(-1)$ by K\"unneth and
affineness. These identifications hold in all three realizations.
Duality is allowed by the exterior power formula, since the
determinant is Tate after finite extension by the weight filtration
and polarization. Tensor products use products of affine generators.

\item For $V_N$ take the finite path truncation with the Tate
summand in \cite[\S\S2--3 and \S4.1]{Zeta}. We use its presentation by
compatible subquotients of smooth affine top cohomology and twists
(in particular the suspension of the path pair), and the motivic
group bound on its Hodge action. The latter group is an extension
of the Tate torus by a unipotent group whose Lie abelianization
has only characters $\chi^j$ for odd $j\ge3$, where $\chi$ acts on
$\Q(1)$. The Lie algebra of the unipotent radical has only exponents at least three,
since each graded piece for its lower central series is a quotient
of a tensor power of the abelianization. This property passes to the Lie
algebra of the unipotent radical of the Hodge image, by taking
the induced filtration. Indeed the Mumford--Tate group lies in the
motivic group by tensor functoriality, projects onto the Tate torus,
and has unipotent kernel there. The lower central filtration of the
ambient unipotent group restricts to this kernel. On each successive
quotient conjugation factors through the same torus. We do not need a dimension formula for
the multiple zeta values.
\end{enumerate}

\begin{lem}[Geometric directions in the fiber]\label{lem:move}
Combine any fixed $1$-motive blocks over $k$, the Tate line, the $m$ elliptic
blocks of Theorem~\ref{th:rel} and $s$ paths with $z_a$ independent
modulo $\calL$. In the fiber Mumford--Tate Lie algebra one can
prescribe arbitrary elements of $\sll^m$ and arbitrary $s$ path
translations simultaneously, acting trivially on the fixed blocks.
The statement also applies with no paths.
\end{lem}
\begin{proof}
Take a smooth open $X$ of the $k$-locus of the base tuple
$(\boldsymbol\lambda,\boldsymbol y)$, where $y_a=e^{z_a}$, and
pass to level. Work on the component with the chosen lift. The
base tuple is a geometric generic point over $k$. All moving elliptic curves are non-CM. Indeed the conjugates of
a CM invariant are CM by transport of endomorphisms. There are only
countably many CM invariants, whereas a transcendental number has
uncountably many conjugates under $\operatorname{Aut}(\C/k)$.
Consider geometric monodromy on $X$. It acts trivially on the constant
systems. Each $\lambda_i$ is nonconstant. Its map to the Legendre
base induces a finite-index image on fundamental groups. Indeed,
restrict to a curve dominating the base and delete finitely many
values to get a finite \'etale cover, then use surjectivity on
fundamental groups on filling in the deleted values. The two
standard Legendre local monodromies at $0,1$ are opposite unipotents
with off-diagonal entries $\pm2$ in a common cycle basis \cite[Lemma~16]{Stix}, giving
Zariski density in $\SL_2$.

By \cite[Lemma~6.3]{ZP} the elliptic monodromy closure is normal in
the generic elliptic Mumford--Tate group. That group contains the
point group, already the full common-determinant group by
Lemma~\ref{lem:pure}, and is bounded above by the polarizations.
A normal Lie subalgebra projecting onto each simple factor contains
each factor, by bracketing with that factor alone. The elliptic
monodromy closure is therefore $\SL_2^m$.

On the unit coordinates no nonzero integral monomial is constant
on $X$. Such a constant would belong to $k^\times$ by descent to
the irreducible $k$-locus, contrary to independence modulo $\calL$.
On a smooth projective model the columns of divisor orders of the
units have full rational rank, since a function with zero divisor
is constant. Loops around smooth general points of the boundary
divisors give these rows as winding vectors. Hence the closure on
the paths is $\Ga^s$. A semisimple group and a vector group have
no common nontrivial connected quotient. The simultaneous
monodromy closure is the product, by the subdirect product lemma.

It remains to place these \emph{geometric} directions in the
\emph{point} group. Descend the diagram and $X$ to a number field
and take its function field $K$, embedded in $\C$ by the generic
tuple. Here $K$ is finitely generated over $\Q$, and its
compositum with $k$ is the function field of the chosen geometric
component. Use a geometric point above this embedding for both
the generic fiber and the base change to $\C$. The direct sum
is a $1$-motive over $K$, with Kummer pieces
$[\Z\to\Gm]$, $1\mapsto y_a$. By \cite[proof of Theorem~2.1, p.~13]{Jossen} a finite-index subgroup of its Galois
image lies in the point Mumford--Tate group over $\Q_2$.
Specifically the open subgroup fixes the finite list of absolute
Hodge tensors cutting out this group. This finite-index assertion
precedes the Lie algebra conclusion in that proof.
The geometric \'etale image comes from the subgroup over $k(X)$,
since the absolute Galois group of the function field surjects
onto the \'etale fundamental group of the smooth base. In fact each
connected finite \'etale cover of a normal integral base remains
connected over the generic point. Betti--\'etale
comparison identifies its Zariski closure with the scalar extension
of the Zariski closure of Betti monodromy. Indeed the chosen
geometric point gives compatible fibers, invariance under extension
of algebraically closed fields identifies the geometric fundamental
groups, and the topological image is dense in the profinite image by
\cite[Exp.~XII, Th\'eor\`eme~5.1]{SGA} and \cite[\S6.1]{ZP}. A finite-index
restriction preserves its identity component. This gives the claimed
inclusion over $\Q_2$, hence over $\Q$ by faithful scalar extension,
and finally over $\C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:rel}]
Choose a basis subtuple of $z$ modulo $D$, of size $s$.
First omit $V_N$. For $\Fo$, Lemma~\ref{lem:move} gives the required
directions. For $\Fa$ apply that lemma with no paths, then
Lemma~\ref{lem:path} to the pure sum with the paths independent
modulo $\Q T$. Lift the elliptic directions through the projection
and correct their translation components using the full kernel.
This also treats algebraic endpoints in the abelian case.

Adding $V_N$ leaves these directions available with zero action on
$V_N$. Indeed, the joint Mumford--Tate group projects onto both
Mumford--Tate groups and lies over their common Tate character. In the common
quotient defined by this subdirect product, the unipotent
radical is the image of the unipotent radical of each group,
since quotients of reductive groups are reductive. On the
$1$-motive side its Lie weights can only be $-1,-2$, since it acts
strictly down the three weights $0,-1,-2$. On the mixed Tate side
they are at most $-6$. The comparisons of weights use the same
weight cocharacter. Over $\C$ take the one acting by $t^{a+b}$
on the Deligne summand $I^{a,b}$ of the full joint system
\cite[\S6.1]{ZP}. Functoriality and tensor compatibility put it
in the joint group, with $\chi$ of weight $-2$. Its two projections
therefore induce the same action on the common quotient. Thus the common quotient is reductive and a quotient
of the Tate torus. It maps back onto that torus with the given
character, so it is precisely the torus. Indeed, for a subgroup projecting
onto both factors, the elements of either factor paired with the
identity form a normal subgroup. Modulo these two subgroups the
joint image is the graph of an isomorphism, and the original group
is the full preimage of that graph. Thus here it is the fiber
product over the Tate torus, as in \cite[\S2]{LLB}.

By Proposition~\ref{prop:point} and \S\ref{sec:frames}, the selected
$3m+s$ entries can take all values under field derivations killing
$P$. They are therefore independent over this finite base in the
sense of $\C$-linear independence of relative forms. Any dependence
modulo $dF$ would use only finitely many constants, and separability
handles their algebraic closure. Thus independence holds over $F$.
The other path forms are rational combinations of the chosen ones,
since $\om_F$ is additive and kills $D$. Finally all the forms
are supported on the field of the theorem up to algebraic extension
by Lemma~\ref{lem:field}. Its transcendence degree bounds their rank.
\end{proof}

\section{Consequences and tests}\label{sec:tests}

\begin{cor}[Zeros of $E_2$, cf.\ {\cite[Question~6.2]{Goel}}]
Let $\rho_1,\ldots,\rho_n$ be zeros of $E_2$ in distinct
$\GL_2^+(\Q)$-orbits. Under the relative inputs, the $4n+1$ numbers
\[
           e,\qquad \rho_i,\ q(\rho_i),\ E_4(\rho_i),\ E_6(\rho_i)
           \quad (1\le i\le n)
\]
are algebraically independent over $\Fo$. In particular one may
adjoin $\pi$ to this list over $k$.
\end{cor}
\begin{proof}
By Nesterenko's theorem \cite{Nes}, the values of $q,E_2,E_4,E_6$
at any point in $\HH$ have transcendence degree at least three.
At each zero of $E_2$ this forces $q,E_4,E_6$ to be independent. Thus its $j$ is transcendental. Let $r$ be the rank of
the $\rho_i$ modulo $\Q$. By Lemma~\ref{lem:field} and
Theorem~\ref{th:rel} over $\Fa$ with $z_i=T\rho_i$,
\[
 3n+r\ \le\
 \trdeg_{\Fa}\Fa\big(\rho_i,q(\rho_i),E_4(\rho_i),E_6(\rho_i):i\le n\big)
 \ \le\ 2n+2r .
\]
For the upper bound retain all $2n$ Eisenstein values and only $r$
representatives for the arguments and their nomes. Hence $r=n$
and all $4n$ entries are independent over $\Fa$. The tuple
$(1,T\rho_1,\ldots,T\rho_n)$ is now independent modulo $\Q T$,
since $T\in\Fa$ and $1/T\notin\Q$. Reapply the theorem to gain
$e$ as well. In particular $e$ and the nomes are multiplicatively
independent modulo $k^\times$, so the same arguments are independent
modulo $\calL$. Applying the $\Fo$ version gives the claimed rank
$4n+1$ on exactly $4n+1$ generators. Finally $\pi\in\Fo$ is
transcendental.
\end{proof}

Using only the absolute inputs, one gets Goel's requested
$4n+1$ entries over $k$ by retaining $\pi$ in the count and applying
\eqref{eq:b2}. Both bounds in the preceding dimension count increase by one. Thus the relative
machinery is optional for the original question.

\begin{cor}[Algebraic invariants]\label{cor:fixed}
Suppose the points of Theorem~\ref{th:abs} have algebraic $j$.
Under the absolute inputs, $\pi$ and the $3n$ entries $\tau_i,j'(\tau_i),j''(\tau_i)$
are algebraically independent over $k$. Under the additional inputs
of \cite[Theorem~8.2]{LLB}, $e,q(\tau_1),\ldots,q(\tau_n)$
are independent over $F_{\rm KZ}$, the algebraic closure of the
fraction field of ordinary Kontsevich--Zagier periods \cite{KZ}.
\end{cor}
\begin{proof}
Use \eqref{eq:general} with no paths. The stated $3n+1$ generators
exhaust the count. In particular $(1,T\tau_1,\ldots,T\tau_n)$
is independent modulo $\Q T$, by dividing a putative relation by
$T$. Apply \eqref{eq:general} again with these arguments, which
already lie in the modular field. It gives joint independence of all
$4n+2$ entries including the exponentials over $k$. The exponentials
are therefore multiplicatively independent modulo $k^\times$.
The arguments lie in $\Fa\subseteq F_{\rm KZ}$ and hence meet
the algebraicity hypothesis of \cite[Theorem~8.2]{LLB}.
This gives the assertion over the larger field.
\end{proof}

\paragraph{Independent route for Corollary~\ref{cor:fixed}.}
Choose a common number field. By
\cite[Theorem~1.1]{Lom} for $n\ge2$ and Serre's open image theorem
\cite[Introduction, (1)]{Serre} for $n=1$, the identity component
of the Zariski closure of the dyadic image has dimension $3n+1$,
the dimension with shared determinant. The fixed orbit
bound \cite[Theorem~7.3 and \S8.1]{Mon} on the sum of their
homologies (each $H^1(1)$ by polarization)
and Lemma~\ref{lem:field} give the first assertion.
Then \cite[Theorem~1.1]{LLB} over $\Fa$ supplies independence of
the exponentials, since the arguments are in $\Fa$. Finish with \cite[Theorem~8.2]{LLB}.
This avoids Proposition~\ref{prop:point}.

\paragraph{A dependent-nome test.}
Take two points $t_1,t_2$ as in Corollary~\ref{cor:fixed} and
$t_3=t_1+t_2$. The first two are algebraically independent, so
the three are non-CM and pairwise Hecke-inequivalent. Here $r=2$,
$q(t_3)=q(t_1)q(t_2)$ and the first two $j$-values are algebraic.
The absolute lower bound is $12$, attained by the twelve generators
\[
 \pi,\quad t_i,j'(t_i),j''(t_i),q(t_i)\ (i=1,2),\quad
 j(t_3),j'(t_3),j''(t_3).
\]
In particular $j(t_3)$ is transcendental. Since $t_3\in\Fa$,
Theorem~\ref{th:rel} with this single new curve and arguments
$1,Tt_1,Tt_2$ even gives the last three values jointly with
$e,q(t_1),q(t_2)$ independent over $\Fo$. The requisite rank
modulo $\calL$ follows from the absolute independence with $e$
in the proof of Corollary~\ref{cor:fixed}.

\begin{cor}[Nomes at repeated isogeny classes]\label{cor:poles}
In the situation of Corollary~\ref{cor:fixed}, for each $i$ take a
finite set $S_i\subset\GL_2^+(\Q)$ acting by fractional linear
transformations. Write $p_i$ for the number of distinct poles
in $\mathbb P^1(\Q)$ of those transformations, counting $\infty$
for an affine map. With the additional inputs of
\cite[Theorems~1.1 and 8.2]{LLB},
\[
 \trdeg_{F_{\rm KZ}} F_{\rm KZ}
  \big(e, q(g\tau_i):1\le i\le n,\ g\in S_i\big)=1+\sum_i p_i.
\]
One may keep any one representative per pole per class along with $e$.
\end{cor}
\begin{proof}
Modulo constants, $(aX+b)/(cX+d)$ is a nonzero rational multiple
of $X$ for $c=0$, and of $1/(X+d/c)$ otherwise. The chosen
functions are rationally independent modulo constants by uniqueness
of partial fractions, one variable at a time. Evaluation preserves
this by Corollary~\ref{cor:fixed}, which also makes $1/T$ independent
of these functions and $1$ over $\Q$. Thus the selected
arguments $Tg\tau_i$ together with $1$ are independent modulo $\Q T$.
They belong to $\Fa$. Apply \cite[Theorems~1.1 and 8.2]{LLB}
successively as above. Clearing denominators makes every omitted nome
algebraic over the chosen ones. For instance $q(2t)=q(t)^2$, while
$q(t)$ and $q(-1/t)$ are independent.
\end{proof}

\section{Three curves with transcendental invariants}\label{sec:three}

There is a sharp family with explicitly dependent nomes.
Take algebraic non-CM $t_1,\ldots,t_n$ in distinct Hecke orbits,
and let $I$ pick a basis of their span modulo $\Q$ of size $r$.
Then under the absolute inputs the following $3n+r+2$ numbers
are algebraically independent over $k$,
\begin{equation}\label{eq:sharp}
   \pi,\quad e,\quad
   j(t_i),j'(t_i),j''(t_i)\quad(1\le i\le n),\qquad
   q(t_i)\quad(i\in I).
\end{equation}
Indeed $1$ and the $Tt_i$ for $i\in I$ are independent modulo
$\Q T$. Divide a relation by $T$ and use the transcendence of
$1/T$ over the algebraic numbers. The arguments already lie in
$k(T)$. Thus \eqref{eq:general} gives the full number of displayed
generators. In particular every $j(t_i)$ is transcendental.
The same list with $\pi$ removed is independent over $\Fo$ under
the relative inputs. The absolute result first gives multiplicative
independence of $e$ and the selected nomes modulo $k^\times$.
Theorem~\ref{th:rel} then gives $3n+r+1$ on the remaining generators.

For a concrete case let $a=\sqrt[3]{2}$ be real and positive. Put
\[
      t_1=ia,\qquad t_2=i(1+a),\qquad t_3=i(1+2a)=t_1+t_2 .
\]
For each imaginary part $x$, $x^2$ is irrational by the rational
basis $1,a,a^2$ of $\Q(a)$. Thus none is CM. If
$(Aix+B)/(Cix+D)$ is purely imaginary for rational coefficients
of positive determinant, then $ACx^2+BD=0$, forcing $AC=BD=0$.
The matrix is diagonal or anti-diagonal, so a pair of related
imaginary parts must have rational ratio or rational product.
No two of the three have proportional coefficient vectors in $1,a$,
and the product of any two has a nonzero $a^2$ coefficient.
This proves the orbit condition. The first two points are independent
modulo $\Q$, and $q(t_3)=q(t_1)q(t_2)$. Thus \eqref{eq:sharp} gives
thirteen independent numbers over $k$, and the relative result gives
twelve over $\Fo$. Counting a third nome direction would be false.

\paragraph{Provenance and verification.}
OpenAI Codex was used extensively to develop, write and audit the
arguments and to check references. We checked selected linear,
bracket and closure steps in Lean and the displayed connection
and modular identities with SymPy. The proofs here are written
arguments. These checks do not certify the comparison theorem or
the full deduction. All OpenAI references below use the repository
at commit \texttt{0a7d702ba75d}.

\clearpage\begingroup
\small\raggedright

\endgroup
\end{document}